\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[left=26mm,right=26mm,top=22mm,bottom=21mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Division of Explicit Finite Dynamical Systems Is NP-Complete},
  pdfauthor={Nuutti Kuosa},
  pdfsubject={Permutation division under the synchronous direct product}}
\makeatletter
\renewcommand{\@maketitle}{\begin{center}
  {\LARGE\@title\par}\medskip
  {\large\@author\par}\smallskip
  \@date
\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\step}[1]{\smallskip\noindent\textit{#1.}\enspace}
\title{Division of Explicit Finite Dynamical Systems Is NP-Complete}
\author{Nuutti Kuosa}
\date{6 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given the successor tables of two finite dynamical systems \(A\) and
\(B\), can we find a system \(X\) whose synchronous product with \(A\)
is isomorphic to \(B\)? We prove that deciding whether such an \(X\)
exists is NP-complete even when \(A\) and \(B\) are permutations. This
answers a question of Naquin and Gadouleau. Different cycle lengths in
\(X\) can contribute to the same cycle length in \(B\). We use their multiplicities to
encode a 3-SAT formula so that its satisfying assignments correspond
bijectively to quotient isomorphism classes. Counting these classes for
permutation inputs is \(\#\mathrm{P}\)-complete under parsimonious reductions.
Hardness holds with distinct, pairwise coprime, squarefree cycle lengths
in \(A\) and squarefree cycle lengths in \(B\). For a formula with \(n\)
variables and \(m\) clauses, the two output tables can be constructed
with \((n+m)^{5+o(1)}\) states in total.
For binary cycle lists, division is NP-complete and counting is
\(\#\mathrm{P}\)-complete under parsimonious reductions when
the divisor has one cycle of length \(4\) and one of each of a growing
set of distinct odd prime squares. On the same family given by
explicit tables, quasipolynomial decision and counting are equivalent
to quasipolynomial algorithms for \(\mathrm{NP}\) and \(\#\mathrm{P}\),
respectively.
\end{abstract}

\section{The division problem}\label{sec:intro}
A finite dynamical system is a nonempty finite set with a map to itself.
Given systems \(A\) and \(B\), can we label the states of \(B\) by pairs
\((a,x)\) so that the first coordinate follows \(A\) and the second
follows a single map \(X\)? We write \(AX=B\) if a bijection identifies
the transition of \(B\) with \((a,x)\mapsto(A(a),X(x))\), and call \(X\)
a \emph{quotient}. Its isomorphism class is a \emph{quotient class}. The input lists the successor of every state in
\(A\) and \(B\). The quotient may have any number of connected components.

Even a four-state permutation can have two different quotients. Write
\(C_d\) for one \(d\)-cycle and \(+\) for disjoint union. Take \(A=C_2\)
and \(B=2C_2\). If \(X=2C_1\), the product has one 2-cycle above each
fixed point of \(X\). If \(X=C_2\), label both factors by 0 and 1. The
product swaps \((0,0)\) with \((1,1)\) and \((0,1)\) with \((1,0)\).
Both quotients therefore give \(B\).

More generally, a pair of states on cycles of lengths \(a,b\) first
returns to its starting position after \(\lcm(a,b)\) steps. The \(ab\)
pairs therefore split into \(ab/\lcm(a,b)=\gcd(a,b)\) cycles of this length, giving
\begin{equation}\label{eq:marks}
                  C_a C_b=\gcd(a,b)\,C_{\lcm(a,b)} .
\end{equation}
A permutation is determined up to isomorphism by the number of its
cycles of each length.

Naquin and Gadouleau asked whether division is NP-complete for general
systems and raised the question even \textquotedblleft on cycles\textquotedblright~\cite[\S7, p.~20]{ng}.
Dor\'e et al.\ recorded the exact complexity of division as unknown~\cite[\S1]{dorre}.
After solving division for connected quotients, they identified removing the
connectivity assumption as a main research direction~\cite[\S6]{dorre}.

\begin{theorem}\label{thm:division}
Deciding whether $AX=B$ for some finite system $X$ is NP-complete
under polynomial-time many-one reductions for explicitly listed
successor tables. NP-hardness holds when $A$ and $B$ are permutations,
the cycles of $A$ have distinct, squarefree, pairwise coprime lengths,
and every cycle length of $B$ is squarefree.
\end{theorem}

\paragraph{Proof idea.}
Suppose \(X=uC_7+vC_{21}+wC_{35}\). Multiplication by \(C_{15}\)
sends all three lengths to \(105\), with multiplicities \(u,3v,5w\).
Thus one entry of the product reads the weighted sum \(u+3v+5w\).
We choose cycle lengths so that several such sums read overlapping
parts of an array. Section~\ref{sec:intervals} encodes intervals on
these sums by a single division equation. Section~\ref{sec:bits}
uses sums of two bits to copy a truth value and sums of three bits
to test clauses. Each satisfying assignment gives one quotient up to
isomorphism. Reading its cycle multiplicities recovers the assignment.

\paragraph{Membership in NP.}
\begin{samepage}
Dennunzio et al.\ established membership in NP for polynomial equations
with a constant side~\cite[Thm.~2]{ddfmp}. For division, if $|A|$ divides
$|B|$, guess a successor table on $|B|/|A|$ states and a bijection
from its product with $A$ to $B$. Bijectivity and commutation with the
two maps can be checked entry by entry. If $|A|$ does not divide $|B|$,
reject. If $B$ is a permutation, surjectivity of the product also
forces $X$ to be a permutation.\par
\end{samepage}

\subsection*{Related work}
\paragraph{Why one unknown matters.}
Porreca reported NP-completeness for a single linear equation with a
constant right-hand side and a variable number of unknowns, crediting
joint work with Bridoux and Naquin-Touileb~\cite{por20}. Ascone, Porreca
and Rolland proved NP-hardness for linear permutation equations with
three unknowns and asked how many unknowns suffice~\cite[p.~2]{apr}.
Porreca and Rolland singled out \(AX=B\) as unclassified~\cite[\S1]{pr25}.
Gadouleau and Johnson also recorded the problem as open for
permutations~\cite[\S1]{gj}.
Theorem~\ref{thm:division} answers the variable-count question for these
linear equations. One unknown suffices even when every input state is
listed. The same instances establish hardness for permutations specified
by cycle lengths and multiplicities in binary, since traversing the
successor tables gives those lists in polynomial time.

\paragraph{Where polynomial algorithms apply.}
The algorithms for restricted cases depend on what we know about the
divisor or the quotient in advance.
Dor\'e et al.\ find a connected quotient, when one exists, in polynomial
time~\cite[Thm.~3.13]{dorre}. Their final question asks for two unknown
connected factors when only the target is given~\cite[\S6]{dorre}.

For permutation inputs, let \(m_A\) be the least common multiple of the
cycle lengths of \(A\), and let \(\tau(m_A)\) count its positive divisors.
After the size check \(|A|\mid |B|\), Bridoux et al.\ count quotient
classes in time \(O\bigl(|B|^3 (|B|/|A|)^{\tau(m_A)}\bigr)\)~\cite[Thm.~1, eq.~(2)]{bcpr}.
This gives one polynomial bound for every family on which \(\tau(m_A)\)
has a constant upper bound, including the case of a fixed \(A\).
They also decide division in polynomial time when every cycle length
of \(A\) greater than one is prime, however many such lengths occur.
For these prime-length divisors they can also list all solutions in
polynomial time when every cycle length of \(B\) divides
\(m_A\)~\cite[\S\S4--6]{bcpr}.
Dennunzio et al.\ decide \(C_p X=nC_q\) in polynomial time even when
\(p,q,n\) are encoded in binary~\cite[Thm.~4]{dfmr}.

Porreca and Rolland solve division in polynomial time when the shortest
divisor cycle length divides all the others~\cite[\S1]{pr25}, as part
of their treatment of pseudo-injective equations~\cite[Thm.~61]{pr}.
A fixed point in the divisor guarantees uniqueness whenever a solution
exists~\cite[Thm.~34]{ng}. Polynomial algorithms are also known for pure
permutation roots~\cite{riva,pcr,pr}. Gadouleau et al.\ relate
polynomial-time division for partial and total systems~\cite{grrv}.

Rolland gives a fixed-parameter algorithm for division, parameterized
jointly by the number of distinct connected component types of \(B\)
and the shortest cycle length of \(A\)~\cite[Thm.~4.43, p.~159]{rolland}.
In our reduction the shortest divisor cycle has length two, while the
number of distinct target cycle lengths grows with the formula. The
divisor has \(\Theta(\log N/\log\log N)\) cycles, where \(N=|A|+|B|\).
Indeed, Section~\ref{sec:size} gives \(\Theta(\log M/\log\log M)\)
coordinates and \(\log N=\Theta(\log M)\) for each construction's scale \(M\).

Prime lengths in the divisor allow a polynomial decision algorithm on
explicit tables~\cite[\S5]{bcpr}. Section~\ref{sec:prime-squares} looks at
the next exponent: one cycle of length \(4\) and one cycle of length
\(p^2\) for each prime \(p\) in a growing set of odd primes.
The lengths remain pairwise coprime. We adapt the interval construction
to obtain NP- and parsimonious \(\#\mathrm{P}\)-completeness for binary
cycle lists and derive a separate quasipolynomial-time consequence
for explicit tables.

After the reduction, Section~\ref{sec:size} bounds its cost in states,
Section~\ref{sec:checks} reports tests and formal verification, and Section~\ref{sec:scalar}
treats scalar polynomials and uniqueness.

\section{Realizing intervals by permutation division}\label{sec:intervals}
Give each of three literal bits a positive weight. The interval from the
smallest weight to the sum of all three accepts exactly the triples with
at least one true bit. How can one product equation enforce both endpoints?

Write \([C_d]Y=y_d\) for the coefficient of \(C_d\) in a finite sum
\(Y=\sum_d y_d C_d\). We extend the cycle product bilinearly to rational
coefficients while constructing the target. A sum represents an actual
nonempty permutation when its coefficients are nonnegative integers
and at least one is positive.

Think of a rectangular array, with an integer labelling each position
along an axis. Labels on different axes will be coprime, so that a
site can be identified from the product of its labels alone.
Choose \(D\ge1\) pairwise coprime integers \(Q_j\ge2\).
For each coordinate \(j\), let \(H_j\) be a nonempty set of distinct
divisors \(h>1\) of \(Q_j\). Choose an integer \(\omega\ge2\)
coprime to every \(Q_j\). This permits both prime labels and the
labels \(p,p^2\) used later. A \emph{site} is a full tuple
and a \emph{face} is a tuple in which any set of coordinates,
possibly none or all, is specified. Their respective
sets are
\[
 V=\prod_{j=1}^D H_j,\qquad E=\prod_{j=1}^D(\{1\}\cup H_j).
\]
The label 1 leaves a coordinate unspecified. A face with just one
unspecified coordinate is a line. For $e\in E$, put
$d_e=\prod_j e_j$ and let $s(e)$ count its unspecified coordinates.
Write $v\succeq e$ when $v\in V$ agrees with all specified
coordinates of $e$. Specified labels must agree exactly, even when
one label divides another. Because the $Q_j$ are coprime, the factors
$e_j=\gcd(d_e,Q_j)$ can be read back from $d_e$.

We store an entry \(0\le x_v\le \kappa_v\) at each site \(v\), with
integral capacity \(\kappa_v\ge0\). A site is \emph{active} if its capacity is positive. On a face \(e\), the weight of an entry
is the product of its labels in the unspecified coordinates. The
weighted sum and its maximum are therefore
\begin{equation}\label{eq:faces}
 f_e(x)=\sum_{v\succeq e}\frac{d_v}{d_e}x_v,\qquad W_e=f_e(\kappa).
\end{equation}
Give each $e$ an integral interval $[L_e,R_e]\subseteq[0,W_e]$ with $L_e\le R_e$.
At a site require $[L_v,R_v]=[0,\kappa_v]$.
A feasible array satisfies $L_e\le f_e(x)\le R_e$ for every $e$.

\paragraph{A one-bit example.}\label{ex:onebit}
Take \(Q_1=15\), \(Q_2=77\), the label sets \(\{3,5\}\) and
\(\{7,11\}\), and \(\omega=2\).
Give the site \((3,7)\) capacity one and every other site capacity zero.
There is just one entry to choose, \(x=x_{(3,7)}\). At \((1,7)\) the
weighted sum is \(3x\), since \(d_{(3,7)}/d_{(1,7)}=21/7=3\).
Give every other face its full interval \([0,W_e]\). The interval at
\((1,7)\) then makes the following choices possible.
\[
\begin{array}{c|c|c|c}
\text{Interval for }3x &[0,3]&[3,3]&[1,2]\\ \hline
\text{Feasible bits }x &0,\ 1&1&\text{none}
\end{array}
\]
The last column explains the rational feasibility assumption in the
next lemma. Neither bit works, yet \(x=\tfrac12\) gives \(3x=\tfrac32\).
As the lemma shows, we can still construct a target permutation \(B\)
for this interval. The resulting equation \((C_2+C_{15}+C_{77})X=B\)
then has no quotient. Figure~\ref{fig:faces} shows the entry and the line
that reads it.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.12cm,y=1.00cm,font=\small]
  \fill[black!10] (0,1) rectangle (1,2);
  \draw (0,0) rectangle (2,2);
  \draw (1,0) -- (1,2);
  \draw (0,1) -- (2,1);
  \node at (1,2.66) {First label $v_1$};
  \node at (0.5,2.25) {$3$};
  \node at (1.5,2.25) {$5$};
  \node[rotate=90] at (-0.74,1) {Second label $v_2$};
  \node at (-0.23,1.5) {$7$};
  \node at (-0.23,0.5) {$11$};
  \foreach \xx/\yy/\entry/\sitelength in
      {0.5/1.5/x/21,1.5/1.5/0/35,0.5/0.5/0/33,1.5/0.5/0/55} {
    \node at (\xx,\yy+0.15) {$\entry$};
    \node[font=\scriptsize] at (\xx,\yy-0.18) {$d_v=\sitelength$};
  }
  \node[anchor=west] at (2.16,1.5) {$f_{(1,7)}=3x$};
  \node[anchor=west] at (2.16,0.5) {$f_{(1,11)}=0$};
  \node at (0.5,-0.36) {$f_{(3,1)}=7x$};
  \node at (1.5,-0.36) {$f_{(5,1)}=0$};
  \node[anchor=west] at (2.16,-0.36) {$f_{(1,1)}=21x$};
\end{tikzpicture}
\caption{The four sites of the one-bit example. The shaded site has
capacity $\kappa_{(3,7)}=1$, and the other three have capacity zero.
On the top row the first label supplies the weight, giving
$3x_{(3,7)}+5x_{(5,7)}=3x$. On the whole array both labels supply
weights, so the shaded site's contribution is $3\cdot7x=21x$.}
\label{fig:faces}
\end{figure}

\paragraph{The construction.}
The interval at \(e\) holds exactly when its two signed distances,
\(f_e(x)-L_e\) and \(R_e-f_e(x)\), are nonnegative. Their sum is the
known width \(U_e=R_e-L_e\). In the candidate quotient we use one
distance as the multiplicity of \(C_{\omega d_e}\), and \(\omega\) times
the other as the multiplicity of \(C_{d_e}\). Multiplying by the
\emph{guard} cycle \(C_\omega\) sends both entries to length \(\omega d_e\).
Since \(\gcd(\omega,d_e)=1\), the cycle rule gives
\(C_\omega C_{d_e}=C_{\omega d_e}\) and
\(C_\omega C_{\omega d_e}=\omega C_{\omega d_e}\).
Each distance thus contributes \(\omega\) times its value, for a total of \(\omega U_e\).

Which distance should go at the longer length? If \(e\) leaves
coordinate \(j\) unspecified, let \(e[j{:=}h]\) specify label \(h\) there.
The face sums satisfy \(f_e=\sum_{h\in H_j}h f_{e[j:=h]}\).
Within each of the two layers, multiplication by \(C_{Q_j}\) sends
the cycles stored for these faces to a common length, with weights
\(1\) and \(h\).
Their changes therefore cancel if \(e\) uses its distance from one
end of the interval and its refinements use their distances from
the other end. We reverse the choice each time a coordinate is
left unspecified.
For any rational array \(x\), put
\[
 z_e(x)=
 \begin{cases}
 f_e(x)-L_e,&s(e)\text{ even},\\
 R_e-f_e(x),&s(e)\text{ odd},
 \end{cases}
 \qquad
 Y(x)=\sum_{e\in E}\bigl(z_e(x)C_{\omega d_e}
             +\omega(U_e-z_e(x))C_{d_e}\bigr).
\]
All displayed lengths are distinct, so \(Y(x)\) has nonnegative
coefficients exactly when \(x\) is feasible. Set
\(A=C_\omega+\sum_j C_{Q_j}\) and compute \(B=AY(0)\) in signed integer
arithmetic. This computation uses only the capacities and intervals.

\begin{lemma}\label{lem:realization}
Suppose that some \(\kappa_v>0\) and that a feasible rational array exists.
\begin{enumerate}
\item[\textup{(a)}] For every rational array \(x\), \(AY(x)=B\).
The target \(B\) is a nonempty permutation.
\item[\textup{(b)}] The map \(x\mapsto Y(x)\) is a bijection from feasible
integral arrays to quotient isomorphism classes for \(AX=B\). Its inverse
reads \(x_v=[C_{\omega d_v}]X\) at each site \(v\).
\item[\textup{(c)}] The number of states in \(B\) satisfies
\begin{equation}\label{eq:states}
 |B|=|A|\,\omega\sum_{e\in E}d_e U_e
 \ \le\ |A|\,\omega\,2^D\sum_{v\in V}d_v\kappa_v .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\step{Independence of the array}
In the one-bit example let \(R\) be the upper bound on \(3x\).
Keep the other three site entries at zero. The multiplicities of \(C_{42}\) and \(C_{14}\) in \(Y(x)\) are
\(x\) and \(R-3x\). Multiplication by \(C_{15}\) sends both to
length 210. The two contributions are \(3x\) and \(R-3x\), giving
\(R\) in all. The third possible length on this line, \(70\), has
multiplicity zero because the site \((5,7)\) has capacity zero.
For the shorter layer, with lower bound \(L\) on \(3x\), the terms
\(2(1-x)C_{21}\) and \(2(3x-L)C_7\) contribute
\(6(1-x)+2(3x-L)=6-2L\) copies of \(C_{105}\) after multiplication
by \(C_{15}\).

For the general calculation fix a coordinate \(j\) and all the other
labels, allowing those labels to be 1. Let \(\delta\) be their product.
Write \(e^{(1)}\) for the face leaving coordinate \(j\) unspecified
and \(e^{(h)}\) for the face specifying \(h\in H_j\) there. The sites
above \(e^{(1)}\) split according to their \(j\)th label. A site with
label \(h\) has weight \(h\) times its weight on \(e^{(h)}\), giving
\[
 f_{e^{(1)}}(x)=\sum_{h\in H_j}h\, f_{e^{(h)}}(x).
\]
Use subscripts \(1,h\) for the corresponding faces. When the array
changes, write \(\Delta f\) and \(\Delta z\) for the changes in these
quantities. Specifying coordinate \(j\) reverses the parity of the
number of unspecified coordinates, so the two kinds of face use
opposite signs. The displayed identity therefore gives
\[
       \Delta z_1+\sum_{h\in H_j}h\,\Delta z_h=0.
\]
Multiplication by \(C_{Q_j}\) gives
\(C_{Q_j}C_{\delta}=C_{\delta Q_j}\) and
\(C_{Q_j}C_{\delta h}=hC_{\delta Q_j}\), since
\(h\mid Q_j\) and \(\gcd(\delta,Q_j)=1\). Both identities also apply with
\(\omega\delta\) in place of \(\delta\). Thus
the change at length \(\omega\delta Q_j\) is the displayed zero sum.
The change at length \(\delta Q_j\) is \(-\omega\) times that sum,
because the widths \(U_e\) stay fixed. Both coefficients are unchanged.
These are all the lengths to which \(C_{Q_j}\) sends this group of
faces, so \(C_{Q_j}Y(x)\) does not depend on~\(x\).
The remaining divisor cycle gives
\begin{equation}\label{eq:guard}
             C_\omega Y(x)=\sum_e\omega U_e C_{\omega d_e}.
\end{equation}
We have proved \(AY(x)=AY(0)=B\). Evaluating at zero gives integer
coefficients, even if zero violates an interval. Evaluating at a
feasible rational array shows that the same coefficients are
nonnegative. At an active site \(v\), the two paired coefficients of
\(Y(x)\) cannot both vanish, since \(U_v=\kappa_v>0\).
Thus \(Y(x)\) is a nonzero nonnegative sum, so its product \(B\)
has a positive coefficient. This proves (a).

\step{Separating the divisor cycles}
For \(k\ge1\), count the states that return to their starting point after \(k\) steps.
A \(d\)-cycle contributes all \(d\) states if \(d\mid k\), and none otherwise.
A pair in a product returns exactly when both coordinates do. Thus
\begin{equation}\label{eq:return-counts}
 \phi_k(Z)=\sum_{d\mid k}d[C_d]Z,
 \qquad \phi_k(ZW)=\phi_k(Z)\phi_k(W).
\end{equation}
The same formulas apply to signed rational sums by expanding the products.
These counts determine the cycle coefficients: once the shorter lengths
are known, subtracting their contributions from \(\phi_k(Z)\) leaves
\(k[C_k]Z\).

For any nonempty permutation \(A\) and signed rational sum \(H\),
this gives the useful implication
\begin{equation}\label{eq:cyclewise}
 AH=0\quad\Longrightarrow\quad C_aH=0
 \quad\text{for every cycle \(C_a\) in \(A\)}.
\end{equation}
Indeed, whenever \(\phi_k(C_a)>0\), also \(\phi_k(A)>0\), so
\(\phi_k(H)=0\). At the other times \(C_a\) itself has no returns.
All the return counts of \(C_aH\) therefore vanish,
and so do its cycle coefficients. This is the fixed-point projection
used in~\cite[\S2]{two-cycles}; \(H\) may contain any cycle lengths.
This separates the divisor contributions; it does not yet imply
\(H=0\). The reconstruction below also uses the full-site coefficients.

\step{Ruling out other cycle lengths}
Suppose \(AX=B\). Surjectivity of \(B\) makes \(X\) a permutation.
Apply~\eqref{eq:cyclewise} to \(H=X-Y(0)\). The guard identity
\eqref{eq:guard} gives
\[
       C_\omega X=C_\omega Y(0)=\sum_e\omega U_e C_{\omega d_e}.
\]
Since \(X\) has nonnegative coefficients, a length \(b\) in \(X\) must give
\(\lcm(\omega,b)=\omega d_e\) for some face with \(U_e>0\).
Since \(\omega\) and \(d_e\) are coprime, we have \(b=h d_e\)
for some divisor \(h\mid\omega\). Every period of \(B\), however,
has greatest common divisor with \(\omega\) equal to either \(1\)
or \(\omega\): this follows directly from the two layers of \(Y(0)\)
and the coprimality of the \(Q_j\) with \(\omega\).
If \(1<h<\omega\), multiplication by \(C_{Q_1}\) would produce a
period whose greatest common divisor with \(\omega\) is \(h\).
This positive contribution cannot cancel, so it cannot occur in \(B\).
Thus \(b=d_e\) or \(b=\omega d_e\).

For the one-bit example with interval \([0,3]\), the guard equality is
\(C_2X=42C_2+14C_6+6C_{14}+2C_{42}\).
A \(15\)-cycle in \(X\), for instance, would produce a \(30\)-cycle
here. That absent length rules it out immediately.

\step{Reading the entries back}
Every feasible integral array \(x\) gives a quotient \(Y(x)\) by (a).
Its coefficients are nonnegative integers, and the coefficient at
\(\omega d_v\) reads \(x_v\). Thus distinct arrays give distinct classes.

Conversely, let \(AX=B\) and read \(x_v=[C_{\omega d_v}]X\) at every
site. This array is integral; its feasibility will follow below.
Part (a) applies to every rational array, so \(H=X-Y(x)\) satisfies
\(AH=0\). By its definition, \(H\) has zero
coefficient at every full-site length \(\omega d_v\).
Its allowed lengths are \(d_e\) and \(\omega d_e\), and
\eqref{eq:cyclewise} gives \(C_aH=0\) for each divisor cycle.

If \(H\ne0\), let \(t\) be its largest length with nonzero coefficient.
It must share a prime factor with every divisor cycle length \(a\).
Indeed, if \(\gcd(a,t)=1\), any length \(s\) contributing to
\(C_{at}\) in \(C_aH\) satisfies \(\lcm(a,s)=at\), hence \(t\mid s\).
Maximality of \(t\) leaves only \(s=t\), with nonzero contribution
\([C_t]H\), contradicting \(C_aH=0\).
In our allowed lengths, sharing a prime with \(\omega\) and with
each \(Q_j\) forces \(t=\omega d_v\) for a full site \(v\).
But those coefficients of \(H\) are zero. Hence \(X=Y(x)\).
Its nonnegative paired coefficients force
\(0\le z_e(x)\le U_e\), so the integral array \(x\) is feasible.
This proves (b).

\step{Counting the states}
For a signed cycle sum \(Z\), sum \(d[C_d]Z\) over its lengths.
This signed state count is multiplicative by~\eqref{eq:marks},
since \(\gcd(a,b)\lcm(a,b)=ab\).
The two terms for a face \(e\) contribute
\[
  \omega d_e z_e(0)+d_e\omega\bigl(U_e-z_e(0)\bigr)=\omega d_e U_e.
\]
Summing and multiplying by \(|A|\) proves the equality in~\eqref{eq:states}.
For the upper bound in~\eqref{eq:states}, replace \(U_e\) by \(W_e\).
In \(d_eW_e\), a site \(v\succeq e\) contributes \(d_v\kappa_v\).
Each coordinate of \(v\) can be kept or left unspecified, so each
site contributes exactly \(2^D\) times. In Figure~\ref{fig:faces}
with interval \([0,3]\), all widths equal the corresponding \(W_e\),
and the bound is attained.
\end{proof}

\paragraph{A weaker hypothesis.}
The support and recovery arguments require only that \(B=AY(0)\) have nonnegative
coefficients. The construction already gives integer coefficients,
and~\eqref{eq:states} gives a positive state count because all widths
\(U_e\) are nonnegative and some \(U_v=\kappa_v>0\).
The rest of the proof then goes through. Appendix~\ref{app:nonnegative}
gives a local test in the prime-label case with at least two primes
per group.

De Loera and Onn proved that feasibility of a \(3\times c\times h\)
nonnegative integer table with prescribed two-dimensional marginals is
NP-complete~\cite[Thm.~1.1]{dlo}. Their marginal sums have unit
coefficients. Here the coefficients \(d_v/d_e\) come from cycle
multiplication.

\section{From a Boolean formula to two successor tables}\label{sec:bits}
How can an interval test a Boolean condition? Suppose two sites on a
line carry bits with weights 3 and 5. The possible sums are 0, 3, 5
and 8, so the interval \([3,5]\) makes the bits opposite. Along a path
of two such tests the original bit reappears at the other end. On a
line with three bits, the weighted sum is at least the smallest of its
three positive weights exactly when at least one bit is 1.
Now imagine testing a clause such as \((x\lor\neg y\lor z)\). We want
one line with three active sites, one for each literal in its clause
position. Give each clause position its own plane. On each plane, copying
lines carry a literal's bit to every address where a clause asks for
it. A second kind of line links the planes so that every occurrence of
\(x\) agrees and every occurrence of \(\neg x\) reads its complement.
The clause line can then test the three bits with a single interval.
The construction below gives each of these lines precisely the sites
it needs.

Take a conjunction of clauses with at most three literals
each~\cite{karp}. If its variables are given by an explicit list,
first add $(x\lor\neg x\lor x)$ for every listed but unused variable.
This preserves both choices for $x$ when we count assignments.
Otherwise the variables are those occurring in the formula. Set aside
the empty cases until the end of the construction. In every remaining
short clause, repeat a literal until the clause has three positions.
Relabel the $n\ge1$ variables. A literal may occur in any position in
many clauses. We give it a copy on each of three planes, one plane for
each clause position. There are $t=2n+1$ identifiers, one for each
signed literal and one padding identifier $\bot$. Padding will let us
test just two planes while giving all three positions a definite address.

\step{Assigning addresses}
Choose the least $u\ge3$ with $u^u\ge t$, and the least $g\ge1$
with $u^g\ge t$. The condition \(u^u\ge t\) ensures \(g\le u\),
and the minimality of \(u\) gives \(u\log u=O(\log(t+2))\)
(Section~\ref{sec:tables}). At a site, \(d_v\) uses one prime per
coordinate, whereas the divisor cycle for a coordinate uses all its
primes. These two bounds keep both lengths polynomial in~\(t\). Assign distinct words in $\{0,\ldots,u-1\}^g$
to the identifiers. The address \(\widehat{\alpha}\) of an identifier
\(\alpha\) is its word with each digit duplicated. A site has three
slots of \(2g\) coordinates each and one plane coordinate with three
values. Fixing the three slots and varying the
plane gives a line through the three clause positions. Each address
coordinate has $u$ labels. Assign a distinct
prime to every label of every coordinate using consecutive primes
starting at 3, taking one address coordinate at a time and the plane
last. A label's weight is the prime assigned to it in its own
coordinate. For example, the digit 0 has positive weight. Let \(H_j\)
be the prime labels on coordinate \(j\), and set
\(Q_j=\prod_{p\in H_j}p\). This choice is also used in the
constructions of Section~\ref{sec:size}. Since all
label primes are odd, we may take the guard prime \(\omega=2\).

\step{Connecting the addresses of one literal}
To copy a bit we need to travel between duplicated words by changing
one coordinate at a time. Let $P$ be the path of digit pairs obtained
by listing $(a,a)$ for
$0\le a<u$ and inserting $(a,a+1)$ between successive diagonal pairs.
For $u=3$ it is
\[
 (0,0),\ (0,1),\ (1,1),\ (1,2),\ (2,2).
\]
A slot ranges through \(P^g\), the Cartesian product of \(g\) such
paths. Why use a pair of coordinates for one digit? Fix either member
of a pair and at most two points of \(P\) remain. This is what lets
a copying line isolate two sites even when the alphabet is large.

On plane $j\in\{1,2,3\}$, for each signed literal $\ell$ fix slot $j$
to \(\widehat{\ell}\) and allow the other two slots to range through
$P^g\times P^g$. Give these sites capacity one and all other sites capacity zero. Each plane thus has one disjoint copy of
$P^g\times P^g$ per literal. The padding address can be visited in
either varying slot because every duplicated word belongs to $P^g$.
On plane $j$, a site with padding in its own slot $j$ has capacity zero.
Plane \(j\) therefore uses its own slot to name the literal being copied.
A line that fixes all three slots to duplicated identifier words and frees
the plane meets plane \(j\) in the copy named in slot \(j\), if that
identifier is a literal. The tests below read the bits on such lines.

\step{Copying a bit}
In each copy we need only enough edges to reach every site. Take a
spanning tree of its Cartesian product graph.
For every tree edge impose a condition on the face leaving only
its varying coordinate unspecified. Exactly the two active endpoints
lie on this line. The plane and its literal are fixed, as is the
partner coordinate of the varying digit. If the two endpoint bits
are $b,b'$ and the two labels are $p,q$, the face sum is $pb+qb'$.
The interval $[\min(p,q),\max(p,q)]$ imposes $b+b'=1$.

We use a simple copying principle. In a nonempty connected network
coloured with two colours, suppose every edge joins opposite colours
and requires opposite bits. There are exactly two solutions: one bit
on one colour and its complement on the other. Both work, and following
a path from any starting site forces all the bits. Readouts of one
colour therefore agree.

Number the positions in $P$ starting at zero. A graph edge reverses
the parity of the sum of the positions in the varying slots.
Every site where all digit pairs are diagonal has even parity.
The copying principle gives one bit $b_{j,\ell}$ at all these sites
in the copy for $(j,\ell)$ and a unique extension to the whole copy.
Figure~\ref{fig:copy} shows one choice of the tree and the sites where
the construction reads the bit.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
  \begin{scope}[x=0.87cm,y=0.87cm]
    \node at (1,3.02) {Digit pairs on $P$};
    \foreach \i in {0,1,2} {
      \node at (\i,-0.44) {\scriptsize $\i$};
      \node at (-0.44,\i) {\scriptsize $\i$};
      \foreach \j in {0,1,2} \fill[black!25] (\i,\j) circle (1.5pt);
    }
    \draw[thick] (0,0)--(0,1)--(1,1)--(1,2)--(2,2);
    \foreach \xx/\yy/\pos in {0/0/0,0/1/1,1/1/2,1/2/3,2/2/4} {
      \fill (\xx,\yy) circle (2.3pt);
      \node[above right,inner sep=2pt] at (\xx,\yy) {\scriptsize $\pos$};
    }
    \node at (1,-0.90) {First digit};
    \node[rotate=90] at (-1.00,1) {Second digit};
  \end{scope}
  \begin{scope}[xshift=5.35cm,x=0.65cm,y=0.65cm]
    \node at (2,5.25) {One literal's copy $P\times P$};
    \foreach \j in {1,...,4}
      \draw[densely dotted,black!55] (0,\j)--(4,\j);
    \foreach \i in {0,...,4} \draw[thick] (\i,0)--(\i,4);
    \draw[thick] (0,0)--(4,0);
    \foreach \i in {0,...,4} {
      \node at (\i,-0.53) {\scriptsize $\i$};
      \node at (-0.53,\i) {\scriptsize $\i$};
      \foreach \j in {0,...,4} {
        \pgfmathtruncatemacro{\copyparity}{mod(\i+\j,2)}
        \ifnum\copyparity=0
          \fill (\i,\j) circle (2.5pt);
        \else
          \draw[fill=white] (\i,\j) circle (2.5pt);
        \fi
      }
    }
    \foreach \i in {0,2,4} \foreach \j in {0,2,4}
      \draw (\i,\j) ++(-0.22,-0.22) rectangle ++(0.44,0.44);
    \node at (2,-1.18) {Position in first slot};
    \node[rotate=90] at (-1.25,2) {Position in second slot};
  \end{scope}
\end{tikzpicture}
\caption{Copying one bit when $u=3$ and $g=1$. On the left the five
positions on $P$ are numbered in path order. On the right only the
solid edges of the grid are used as copying lines. They form a spanning
tree. If the bit at $(0,0)$ is $b$, filled sites carry $b$ and open
sites carry $1-b$. At the nine boxed sites both slots contain
duplicated digits. All nine have even parity and carry \(b\). The tests
that compare literal signs or check clauses read the bit only at boxed sites.}
\label{fig:copy}
\end{figure}

\subsection{Identifying a literal across the three planes}
Write $(\alpha_1,\alpha_2,\alpha_3)$ for the line that fixes the
three slots to their respective diagonal words \(\widehat{\alpha_i}\)
and leaves the plane unspecified. On it, plane $j$ has an active
endpoint precisely when $\alpha_j$ is a literal. Its bit there is
$b_{j,\alpha_j}$. For example, $(x,\bot,\neg x)$ exposes the bit for
$x$ on the first plane and the bit for $\neg x$ on the third. The
second plane contributes zero. Let $\pi_1,\pi_2,\pi_3$ be the plane primes.

For each variable $x$ and every ordered pair $j\ne k$, place $x$
in slot $j$, $\neg x$ in slot $k$ and $\bot$ in the remaining slot.
We call these six lines the \emph{sign tests} of \(x\). On each line impose the interval
$[\min(\pi_j,\pi_k),\max(\pi_j,\pi_k)]$. It forces exactly one of
$b_{j,x},b_{k,\neg x}$ to be one. The six conditions form the cycle
\[
 b_{1,x},\ b_{2,\neg x},\ b_{3,x},\ b_{1,\neg x},\
 b_{2,x},\ b_{3,\neg x},\ b_{1,x}.
\]
Thus the three positive copies agree and the three negative copies
are their complements. A truth value for $x$ satisfies all six
conditions and determines all six bits.

\subsection{Enforcing a clause}
For each clause $(\ell_1\lor\ell_2\lor\ell_3)$ impose on its line
$(\ell_1,\ell_2,\ell_3)$ the interval
\begin{equation}\label{eq:clause}
   \min(\pi_1,\pi_2,\pi_3)
   \ \le\ \pi_1 b_{1,\ell_1}+\pi_2 b_{2,\ell_2}+\pi_3 b_{3,\ell_3}
   \ \le\ \pi_1+\pi_2+\pi_3 .
\end{equation}
All three planes are active, also when literals repeat. This interval
excludes exactly the all-zero triple.

Could two instructions give the same line incompatible intervals?
A copying line fixes its plane and the address of its owning literal.
It therefore belongs to one copy, and its two active endpoints determine
a single tree edge. Both other kinds of line vary the plane. A sign
test has one padding slot, which identifies the remaining pair of
positions. A clause has three literal addresses. Repeating an ordered
clause simply repeats its interval. This accounts for every marked line.
Give each remaining face its full interval \([0,W_e]\).
Table~\ref{tab:lines} summarizes the three kinds of test.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}llll@{}}
\hline
Line & Free coordinate & Active sites & Boolean test\\
\hline
Copying edge & one address digit & two endpoints & opposite bits\\
Sign test & plane & two planes & opposite bits\\
Clause & plane & three planes & at least one 1\\
\hline
\end{tabular}
\caption{The marked lines in the duplicated-digit construction.
Each line reads its active sites with the positive labels of its free
coordinate as weights. Unmarked faces keep their full intervals and
impose no additional condition.}
\label{tab:lines}
\end{table}

A satisfying assignment determines the six bits for each variable.
The copying trees extend those bits uniquely by parity, and capacity
zero forces every inactive entry to zero. The clause intervals then
hold by~\eqref{eq:clause}. Conversely, read \(b_{1,x}\) from a feasible
integral array for each variable \(x\). The six-cycle and the clause
intervals make this a satisfying assignment, and the copying trees
force the array to be its parity extension. This gives a bijection
from satisfying assignments to feasible integral arrays.
Lemma~\ref{lem:realization} gives a second bijection from these arrays
to quotient classes.

A feasible \emph{rational} array exists even if the formula has no
satisfying assignment.
Give every active site value $1/2$ and every unused one zero.
On a two-endpoint line the weighted sum is $(p+q)/2$, which is
between its two labels. On a clause line it is
$(\pi_1+\pi_2+\pi_3)/2\ge\min_j \pi_j$. All other faces have their default
intervals. Lemma~\ref{lem:realization} therefore constructs a
nonempty integral target on satisfiable and unsatisfiable inputs
alike, and supplies the converse for arbitrary candidate quotients.

The half array gives a further property of the constructed instance.
All coefficients of \(Y(x)\) at this array are nonnegative half-integers.
Doubling their multiplicities gives a genuine quotient of $B+B$ by
$A$, even when the original formula is unsatisfiable.

\step{Empty cases}
After accounting for unused variables, an empty conjunction has one
assignment and gives $(C_2,C_2)$ with unique quotient $C_1$. A formula
containing an empty clause has no satisfying assignment. For this case take
$(A,B)=(C_2+C_3,C_2+3C_6)$. A fixed point of a quotient would give a
3-cycle in $B$ upon multiplication by $C_3$. Since $B$ has no such
cycle, the only possible contributions to its 2-cycles come from
$C_2 C_2=2C_2$. Yet $B$ has just one 2-cycle. This fixed instance
also satisfies $(C_2+C_3)(C_2+C_6)=2C_2+6C_6$.

\subsection{Writing the successor tables}\label{sec:tables}
At this point a formula has determined two lists of cycles. A short
list can describe a very large permutation. To finish the reduction
in the explicit input model we must bound the number of states in
the cycles, including all their copies.
The divisor has $6g$ address cycles, one plane cycle and $C_2$.
Every coordinate cycle length $Q_j$ is a product of distinct primes
assigned only to that coordinate. Thus the lengths of $A$ are
squarefree and pairwise coprime. Every length in $B=AY(0)$ is the
least common multiple of squarefree lengths and is also squarefree.
At the feasible half array, \(Y(x)\) is nonnegative, so
\eqref{eq:guard} gives at least \(2\kappa_v=2\) copies of
\(C_{2d_v}\) in \(B=AY(x)\) for every active site \(v\).
These lengths are distinct. Their number grows with the number of variables.

For $u>3$, minimality gives $(u-1)^{u-1}<t$, hence
$u\log u=O(\log(t+2))$, including $u=3$ after changing the constant.
Also $g\le u$. The $6gu+3$ address and plane primes have largest
value $p_*=u^{O(1)}$ by the bound on the $i$th prime
$p_i=O(i\log(2i))$~\cite[p.~69, (3.13)]{rs}. They can be found by deterministic
sieving. An address cycle length is at most $p_*^u$, and the plane cycle length
is at most $p_*^3$. Each site length uses one label from each
coordinate, hence is at most $p_*^{6g+1}$. Each of these bounds is
$t^{O(1)}$.

There are $D=6g+1$ coordinates and $|E|=4(u+1)^{6g}=t^{O(1)}$
faces. Since all capacities are at most one,
\eqref{eq:states} gives
\[
       |B| \ \le\ 2|A|\,2^{6g+1}|V|p_*^{6g+1}=t^{O(1)}.
\]
The algorithm sieves for the prime labels, enumerates the sites and
faces, constructs the copying trees, and marks the sign tests and
the lines of the input clauses. These steps take polynomial time in
the formula length. A scan of the sites for each face suffices to
compute~\eqref{eq:faces}. In forming \(Y(0)\),
\(\lvert z_e(0)\rvert\le W_e\le |V|p_*^{6g+1}\) and
\(\lvert U_e-z_e(0)\rvert\le W_e\).

There are at most \(2|E|(D+1)\) pairs of signed terms of \(Y(0)\) and
cycles of \(A\). For each pair compute its output length by the
least common multiple and its signed contribution by multiplying by the
greatest common divisor, as in~\eqref{eq:marks}. The lengths and contributions
have polynomial bit length. Sorting the contributions by length and
summing them takes polynomial time. Each partial sum is bounded in
absolute value by the sum of the absolute contributions.
Finally, writing a \(d\)-cycle uses \(d\) consecutive successor entries.
The state bound counts every copy that must be written.
Both tables together require \(O(N\log(2+N))\) bits for \(N=|A|+|B|\).
This proves Theorem~\ref{thm:division}.

The three one-bit intervals of Section~\ref{sec:intervals} also admit
a direct check. Building their successor tables and recovering the
quotients gives two classes for \([0,3]\), one for \([3,3]\) and none
for \([1,2]\). Section~\ref{sec:checks} gives the table sizes and
describes the independent decoder.

\begin{samepage}
\subsection{Counting quotient classes}\label{sec:count}
\begin{corollary}\label{cor:count}
For explicitly given permutations, counting the isomorphism classes
of $X$ satisfying $AX=B$ is $\#\mathrm{P}$-complete under parsimonious
polynomial-time reductions. The hardness holds with all the cycle
restrictions of Theorem~\ref{thm:division}. All instances produced
by the reduction also satisfy $A\mid(B+B)$.
\end{corollary}
\end{samepage}
\begin{proof}
Counting satisfying assignments to clauses of width at most three
is $\#\mathrm{P}$-complete under count-preserving reductions
\cite[\S3, Facts 1--2]{valiant}. In the bounded-fan-in circuit
encoding, variables for internal gate values have a unique assignment
given the inputs. Each gate relation uses at most three variables,
and a unit clause requires the output to be true.
The construction above gives one quotient class for each satisfying
assignment and no others, including the unused-variable and fixed
empty cases. This proves parsimonious hardness. Doubling the
half array, or using the stated products in the fixed cases,
gives \(A\mid(B+B)\).

To count quotient classes, each class must have exactly one accepting
certificate. Guessing a labelled successor table could count the same
permutation many times. Its list of cycle multiplicities is unique.
If \(|B|/|A|\) is not integral, reject. Otherwise set \(n_X=|B|/|A|\)
and guess the multiplicity of each cycle length
$1,\ldots,n_X$, using exactly $\lceil\log_2(n_X+1)\rceil$ bits per entry.
Check that the total size is $n_X$, and use the cycle rule to compare
the product with the cycle histogram of $B$. This is polynomial in
the explicit table sizes. Every quotient class yields exactly one
accepting string.
\end{proof}

A procedure that halts in polynomial time on every input and returns a
quotient on every yes-instance would decide 3-SAT in polynomial time.
For the constructed permutation instances, an output can be checked
by testing bijectivity and comparing the cycle multiplicities of
$AX$ and $B$.

\section{The cost in states}\label{sec:size}
How many states do we pay for each bit in the reduction? Consider a
nontrivial formula. We use the guard prime \(2\), and each active site
has capacity one and interval \([0,1]\). Put \(V^+=\{v:\kappa_v=1\}\).
Keeping just the terms for these sites in the exact state count
\eqref{eq:states} gives the lower bound below. The upper bound from
the same lemma includes all faces.
\[
  2|A|\sum_{v\in V^+} d_v
  \ \le\ |B|\ \le\
  2^D\,2|A|\sum_{v\in V^+} d_v .
\]
In each construction \(2^D\) grows more slowly than any fixed positive
power of the input scale. It therefore suffices to count the divisor
states, the length \(d_v\) at an active site, and the active sites.
For example, the first row of Table~\ref{tab:state-cost} gives
\(2+12+3=17\) for the exponent of \(N=|A|+|B|\).

\begin{table}[htbp]
\centering
\begin{tabular}{@{}lccccc@{}}
\hline
Construction & Scale \(M\) & \(|A|\) & \(d_v\) & \(|V^+|\) & \(N\)\\
\hline
Duplicated digits & \(2n+1\) & 2 & 12 & 3 & 17\\
One checksum & \(2n+1\) & 0 & 6 & 3 & 9\\
Test and literal addresses & \(n+m\) & 0 & 4 & 1 & 5\\
\hline
\end{tabular}
\caption{State counts for \(n\) variables and \(m\) padded clauses.
In the last four columns, an entry \(a\) means the quantity is
\(M^{a+o(1)}\) as \(M\) grows. The estimate for \(d_v\) holds uniformly
at all active sites. In particular, a zero allows subpolynomial growth.}
\label{tab:state-cost}
\end{table}

The improvements change how addresses are stored and connected.
A checksum replaces the duplicated digits with fewer coordinates
and a smaller alphabet. Separate test and literal addresses then
activate only the routes needed to deliver bits to tests, reducing
the number of address slots from three to two.
The interval tests for copying bits and satisfying clauses stay the same.

\subsection{Size of the duplicated-digit construction}
We need only the elementary estimate
\(\log(r!)=(1+o(1))r\log r\). Indeed, for
\(h=\lfloor r/\log r\rfloor\), all but the first \(h\) factors of
\(r!\) are at least \(h\). Thus \(h^{r-h}\le r!\le r^r\), and
taking logarithms gives the estimate as \(r\) tends to infinity.

Let \(t=2n+1\) count the identifiers. For the construction in
Section~\ref{sec:bits}, minimality of \(u\) and \(g\) gives
\(\log t\sim u\log u\) and \(g\log u=\log t+O(\log u)\), so \(g\sim u\).
There are \(r=6g\) address coordinates. The largest prime \(p_*\) is at
most \(u^{2+o(1)}\) by the prime bound in Section~\ref{sec:tables}.
The groups receive consecutive primes in coordinate order. Thus every
prime in group \(j\ge2\) is at least \((j-1)u\). The last address cycle
alone has length at least \(((r-1)u)^u\). Each address cycle has length
at most \(p_*^u\), and hence \(|A|=t^{2+o(1)}\).
At every site the same ordering gives
\[
 u^{r-1}(r-1)!\ \le\ d_v\ \le\ p_*^{r+1},
 \qquad d_v=t^{12+o(1)}
\]
by this estimate. There are exactly \(6n(2u-1)^{2g}=t^{3+o(1)}\)
active sites. Since \(D=r+1\) gives \(2^D=t^{o(1)}\), the two bounds
on \(|B|\) yield \(N=t^{17+o(1)}\), uniformly over the clauses and the
choice of copying trees.

\subsection{A shorter address with one checksum}
Can we still isolate two endpoints on a copying line with fewer
coordinates? Duplicating every digit used \(2g\) coordinates for a word
of length \(g\). We will use just one extra digit to record a checksum,
bringing the cost down to \(g+1\).

We also shrink the alphabet. A group with \(u\) labels costs up to
\(p_*^u\) states in a single divisor cycle. We would like that cost to
be \(t^{o(1)}\), while retaining enough words to name all \(t\)
identifiers. Let \(\lambda\ge3\) be the least integer with
\(\lambda^\lambda\ge t\), set
\(u=\max(3,\lceil\lambda/\lceil\log_2\lambda\rceil\rceil)\), and take
the least \(g\ge1\) with \(u^g\ge t\). Dividing the alphabet size by
a logarithmic factor makes \(u=o(\lambda)\), yet
\(\log u\sim\log\lambda\). Thus the required word length still satisfies
\(g\sim\lambda\).

For a word \(a=(a_1,\ldots,a_g)\), put
\(\sigma(a)=\sum_i a_i\bmod u\). A varying slot can occupy any of the
\(2u^g\) sites
\[
      S(a)=(a,\sigma(a)),\qquad I(a)=(a,\sigma(a)+1\bmod u).
\]
Think of \(S(a)\) as a stable address and \(I(a)\) as the intermediate
site on a move to the next address. In base three, for instance, a move
from \(S(2,1)\) to \(S(0,1)\) visits
\((2,1,0),(2,1,1),(0,1,1)\), including the wraparound from digit
\(2\) to digit \(0\). Give every identifier a distinct word,
including the padding identifier. Its address is the corresponding
\(S\) site. On plane \(j\) fix slot \(j\) to the stable address of its
literal and let the other two slots vary independently. Sign and clause
tests still take place at stable addresses.

Join \(S(a)\) to \(I(a)\). From \(I(a)\) one can move to \(S(a')\)
whenever \(a'\) is obtained by increasing one digit of \(a\) by one
modulo \(u\). This second edge keeps the checksum fixed, even when
the digit wraps around. Why do we see exactly two possible sites on
each coordinate line? If a digit varies, the other digits and the
checksum determine it uniquely for each of the two types. If the
checksum varies, the word fixes its two possible values. Hence an
edge line in one copy isolates its two endpoints.

These edges form a connected bipartite graph on the slot, since a path
of length two increments any digit of a stable site and each edge joins
an \(S\) site to an \(I\) site. In the product of the two varying slots,
the parity of the number of \(I\) slots changes along every edge.
In particular, all pairs of stable addresses have even parity. As in
Section~\ref{sec:bits}, impose complementary bits along a spanning
tree. The copying principle gives a unique extension of each literal bit;
the six sign tests still
identify the copies of a variable, and every clause still reads its
three literal bits. Assigning \(1/2\) at every active site remains
feasible. Lemma~\ref{lem:realization} therefore gives the same
assignment--quotient bijection and cycle restrictions.

For the state count, put \(r=3(g+1)\), so \(D=r+1\). We have
\(\log t\sim\lambda\log\lambda\). Assign consecutive primes in
coordinate order as before. The largest prime has index \(O(gu)\),
so \(\log p_*\le(2+o(1))\log\lambda\). The \(r\) address groups each
cost at most \(p_*^u\) states and the plane group at most \(p_*^3\).
Since \(u=o(\lambda)\), this gives \(\log |A|=o(\log t)\) as intended.
At every site we again have
\[
       u^{r-1}(r-1)!\le d_v\le p_*^{r+1}.
\]
Here \(\log u\sim\log r\sim\log\lambda\), so the factorial estimate gives
\[
 \log\bigl(u^{r-1}(r-1)!\bigr)
       =(2+o(1))r\log\lambda=(6+o(1))\log t.
\]
The upper bound matches this, using \(\log p_*\le(2+o(1))\log\lambda\).
The \(6n\) literal copies each have \((2u^g)^2\)
active sites, giving \(t^{3+o(1)}\) in total. Since \(2^D=t^{o(1)}\),
we obtain \(N=t^{9+o(1)}\), uniformly over formulas and copying trees.
Enumerating the \(4(u+1)^r=t^{3+o(1)}\) faces and writing the tables
as in Section~\ref{sec:tables} takes polynomial time in the formula
length. The estimates count states. Writing their successors in binary
adds at most a logarithmic factor.

\subsection{Routing by test and literal}\label{sec:routing}
In the checksum construction a literal occupies an entire product
of two slot graphs on a plane, although a test of that literal
on the plane reads it at just one site. To reduce the cost further, we give
separate addresses to tests and literals. A \emph{test} is a clause
or one of the six sign tests of a variable. At stage zero a test
keeps its address fixed and follows a path from padding to the
literal it reads. At stage one the literal keeps its address fixed,
and a tree joins the tests that read it. A single edge between
the two stages at each such meeting point makes all occurrences of that
literal on the plane read the same bit. Only the paths and trees needed to deliver
those bits have to be activated. Figure~\ref{fig:routing} follows two tests
that request the same literal.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  bit/.style={draw,rounded corners=2pt,minimum width=0.7cm,
              inner ysep=2pt,inner xsep=3pt}]
  \node at (1.35,1.73) {Stage 0};
  \node at (5.45,1.73) {Stage 1};
  \node[anchor=east] at (-0.60,1.02) {Test $\tau$};
  \node[anchor=east] at (-0.60,0) {Test $\tau'$};
  \foreach \yy/\test in {1.02/t,0/s} {
    \node[bit] (pad\test) at (0,\yy) {$b$};
    \node[bit] (lit\test) at (2.75,\yy) {$b$};
    \node[bit] (tree\test) at (5.45,\yy) {$1-b$};
    \draw[densely dashed] (pad\test) -- node[above,font=\scriptsize]
      {even path} (lit\test);
    \draw (lit\test) -- node[above,font=\scriptsize]
      {one edge} (tree\test);
  }
  \draw[densely dashed] (treet) -- node[right,font=\scriptsize]
    {even path} (trees);
  \node at (0,-0.47) {Padding $\bot$};
  \node at (2.75,-0.47) {Literal $\ell$};
  \node at (5.45,-0.47) {Literal $\ell$};
\end{tikzpicture}
\caption{Two tests on one plane request the same literal $\ell$.
Each stage-zero path varies the literal address at a fixed test.
A single stage edge then reverses the bit. The stage-one tree joins
the two stable test addresses at fixed $\ell$. Its path has even
length because stable and intermediate sites alternate. Dashed lines
stand for paths with their internal sites omitted. Both tests therefore
read \(b\) at padding.}
\label{fig:routing}
\end{figure}

Use two address slots, a stage coordinate with two labels and a
plane coordinate with three labels. Give distinct identifiers to
the \(m\) clauses and the \(6n\) sign tests of Section~\ref{sec:bits}.
A clause requests one literal on each of its three planes, even if it
repeats a literal. A sign test requests a literal on two planes.
There are \(m+6n\) test identifiers and \(2n+1\) literal or padding
identifiers. Thus a common address space of capacity
\(T=\max(m+6n,2n+1)\) suffices for either slot. Choose
\(\lambda,u,g\) as in the checksum construction with \(T\) in place
of \(t\). Each slot uses its own prime labels on the same abstract
checksum graph with \(g+1\) coordinates. Write \(S(\alpha)\) for the
stable address of identifier \(\alpha\), including \(S(\bot)\) for
padding in the literal slot.

On each plane give the following sites capacity one, and give every
other site capacity zero.
\begin{itemize}
\item At stage zero, fix the test slot to \(S(\tau)\) for each
participating test \(\tau\). In the literal slot take a path from
\(S(\bot)\) to \(S(\ell)\), where \(\ell\) is the literal requested on
this plane. Mark its edges.
\item At stage one, fix the literal slot to \(S(\ell)\) for each
requested literal \(\ell\). In the test slot choose one test requesting
\(\ell\) and join its stable address to those of all the others.
Take a spanning tree of the union of the paths and mark its edges.
If only one test requests \(\ell\), the tree is a single site.
\end{itemize}
For both stages we route between stable addresses by incrementing
digits in coordinate order. There are at most \(u-1\) increments per
digit and two edges per increment, hence at most \(2g(u-1)\) edges
per route. Use a fixed vertex order to select each spanning tree.

Which active sites does each marked line read?
\begin{enumerate}
\item A stage-zero edge line fixes the plane, stage and test address,
so only one path can meet it. Its two marked endpoints are active.
The two-site property of the checksum graph excludes any further site.
\item A stage-one edge line fixes the plane, stage and literal address,
so only one tree can meet it. The same two-site property isolates its
endpoints.
\item For an occurrence \((\tau,\ell)\), mark the stage line through
\((S(\tau),S(\ell))\) on its plane. It meets the end of the test path
and a site of the literal tree. These are its only two sites, since
the stage takes just two values. A path or tree may visit another
stable address along its route. We mark the stage line there only
if the address pair is itself a requested occurrence.
An unmarked stage line may contain sites from different components;
its full interval imposes no relation between their bits.
\item The plane line through \((S(\tau),S(\bot),0)\) reads exactly the
planes participating in \(\tau\). Only those planes have a stage-zero
path for that test, and each such path starts at padding.
\end{enumerate}
On the first three kinds of lines impose the complementary-bit interval
for their two endpoint primes. On a plane line impose its sign or
clause test. Every other face receives its default interval. Lines
from different kinds free different coordinates or fix different
stages. At a given stage, edge lines for different tests (at stage
zero) or different literals (at stage one) have different fixed
addresses. If two traversals use the same line, its two endpoints
give the same interval.

For each plane and literal, its stage-one tree and the stage-zero
paths attached to it form one connected copying component.
Colour a site by its stage plus the number of \(I\) addresses in
its two slots, modulo two. Every address edge changes one address
type, and every stage edge changes the stage, so all copying edges
join opposite colours. Every padding readout
\((S(\tau),S(\bot),0)\) has colour zero. The copying principle
therefore gives the same bit \(b_{j,\ell}\) at all occurrences of
this literal on this plane and extends it uniquely to the component.
Every literal is requested on each plane by the sign tests.
The sign and clause tests work exactly as in Section~\ref{sec:bits},
giving the assignment--quotient correspondence. The feasible half
array is unchanged.

There are \(r=2(g+1)\) address groups followed by the stage and plane
groups of sizes two and three. Assign consecutive odd primes in that
order and retain the guard prime \(2\). Here \(T=\Theta(n+m)\) and
\(g\sim\lambda\). As before, \(|A|=T^{o(1)}\). At every site the
bounds \(u^{r-1}(r-1)!\le d_v\le p_*^{r+2}\) give \(d_v=T^{4+o(1)}\)
by the same calculation, now with \(r\sim2\lambda\).
The \(3m+12n\) participating test--plane pairs give distinct stage-zero
padding sites. Each pair needs at most one route in each stage, so both
stages together use \(O((n+m)gu)\) sites. Hence \(|V^+|=T^{1+o(1)}\).
Since \(2^{r+2}=T^{o(1)}\), the state-count bounds yield
\(N=(n+m)^{5+o(1)}\). There are \(12(u+1)^r=T^{2+o(1)}\) faces,
and the construction takes polynomial time including the explicit
output. In particular, \(N=n^{5+o(1)}\) when \(m=O(n)\). For
unrestricted clause density the three-slot construction gives the
separate bound \(N=(2n+1)^{9+o(1)}\).

\section{Computational checks and formal verification}\label{sec:checks}
These computations illustrate the reduction on instances small enough to
check independently. For the \hyperref[ex:onebit]{one-bit example in Section~\ref*{sec:intervals}},
we built the three target successor tables. In the order of the intervals
\([0,3]\), \([3,3]\) and \([1,2]\), they contain respectively \(15\,792\),
\(11\,844\) and \(13\,160\) states. From their cycle types we recovered
two, one and zero quotient classes. For each quotient we built its
product table with \(A\) and checked its cycle type against the target.

For the SAT constructions we stored each cycle length with its
multiplicity. Equation~\eqref{eq:marks} lets us multiply these lists
exactly, even for the following targets built from the single clause
\((x\lor\neg x\lor x)\).
\[
\begin{array}{lrr}
\text{Construction} & \text{Distinct cycle lengths in }B & |B|\\ \hline
\text{Duplicated digits} &27\,693 &329\,236\,589\,030\,252\,537\,126\\
\text{Test and literal addresses} &58\,868 &42\,733\,726\,046\,144\,284\,221\,840
\end{array}
\]
The state counts depend on the identifier addresses and copying trees.
The table uses the fixed choices in the reproduction package linked below:
\texttt{compile\_formula} in \path{three_plane_cycles.py} and
\texttt{ambient\_check} in \path{check_routed.py}, respectively.
For duplicated digits, \(x,\neg x,\bot\) receive digits \(0,1,2\);
the tree decreases the first positive path-position coordinate,
scanning the two varying slots in increasing order and the digit
pairs of each slot in order.
The routed code puts padding first in the address order and uses
breadth-first copying trees with deterministic tie breaking.
These large targets are stored as cycle lists; the polynomial bounds
on expanded successor tables are asymptotic.

The clause is a tautology, so a decoder should find two quotient classes.
Replacing it by \((x\lor x\lor x)\) leaves one assignment. Adding
\((\neg x\lor\neg x\lor\neg x)\) to that clause leaves none.
A separate decoder receives just the cycle lists of \(A\) and \(B\).
It factors the lengths in \(A\) to recover the prime groups and reads
the coefficients in \(B\) to reconstruct the interval constraints.
It then enumerates the feasible bits without access to the formula. For the duplicated-digit construction, which uses 150 active sites
for one variable, it reconstructed the constraints, found respectively
two, one and zero quotient classes, and verified each quotient by
multiplication. For the two-address construction in
Section~\ref{sec:routing}, the decoder reconstructed all \(49\,152\)
faces on each of the three inputs and found the same counts.

For seven formulas with one to five variables we also compared the
assignments obtained from the two-address interval constraints with
direct Boolean enumeration. The two sets agreed for every formula.
The formulas, scripts and per-instance counts are in the
\href{https://github.com/nuuttikuosa/mathematics-research-artifacts/tree/f7145d276719e9700345a68590a65b3215957b68/explicit-finite-dynamics-division}{reproduction package (commit \texttt{f7145d2})}.

\subsection{Formal verification and its scope}\label{sec:formalization}
Three Lean~4 formalizations are registered in Palomar, a public registry
of formal proofs. Each is pinned to a fixed source revision. They cover
the following statements of this paper:
\begin{itemize}
\item Lemma~\ref{lem:realization}: the general coprime-axis interval
construction, its exact target and state count, and the bijection with
all quotient classes, including quotients given as arbitrary state
maps~\cite{palomar-two}.
\item Lemma~\ref{lem:square-intervals}: the prime-square interval
construction and its bijection with all quotient classes, again with
arbitrary-map coverage~\cite{palomar-six}.
\item Theorem~\ref{thm:division} and Corollary~\ref{cor:count}:
NP-completeness for general explicit successor tables and parsimonious
\(\#\mathrm P\)-completeness for permutation inputs. The registered
parsimonious reduction also satisfies the divisor and target
restrictions of Theorem~\ref{thm:division} and
\(A\mid B+B\)~\cite{palomar-complexity}. The restricted form of the
NP-hardness in Theorem~\ref{thm:division} follows from it but is not a
separately registered statement.
\end{itemize}
The last formalization includes polynomial Turing-machine time in its
specified explicit bit encoding. Its membership theorems take valid
instances with that encoding; a theorem rejecting every malformed bit
string is not part of the registered claim. Its SAT reduction obtains
the quotient bijection from the formalized Lemma~\ref{lem:realization}.

The registry records Lean~4.35.0, pinned dependencies, and additional
kernel checks by NanoDa and con-ron. The registered proofs use only
Lean's standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The entries record automated review, not a human
referee report. Their exact statements, source commits and verification
evidence are linked in the references; the maintained sources are in
the \href{https://github.com/nuuttikuosa/finite-dynamics-division-lean}{Lean repository}.

There is a further local development for
Corollary~\ref{cor:square-binary}. Beyond the previously archived
prime-square reduction, it implements the binary membership verifier
and proves its polynomial Turing-machine time. Canonical certificate
slots give one accepted witness per quotient class. The resulting
declarations \path{restricted_NPComplete} and
\path{restricted_sharpPComplete} in
\path{ExplicitDivision/SquareVerifierComplete.lean} cover the full
well-formed restricted binary input family, not only reduction outputs.
Recognizing this family among arbitrary bit strings, including primality
testing, is not part of this formalization. Supplementary source material
is available in the
\href{https://github.com/nuuttikuosa/finite-dynamics-division-lean/blob/6028c27aebf8f47ea3437263aeef94f5209a06ea/provenance/prime-square-binary-lean-20261206.zip}{version-pinned repository archive}
\path{prime-square-binary-lean-20261206.zip}
(\mbox{SHA-256} prefix \texttt{a96da3a28e0f6369};
\href{https://github.com/nuuttikuosa/finite-dynamics-division-lean/blob/6028c27aebf8f47ea3437263aeef94f5209a06ea/REGISTRY_STATUS.md}{full checksum}).
It contains the source snapshot, dependency pins, and the recorded build
and axiom checks. These additional results are separate from the three
Palomar entries.

The optimized \((n+m)^{5+o(1)}\) state bound, the explicit-input
quasipolynomial consequences of Section~\ref{sec:prime-squares}, and
the other consequences outside the named statements are not covered
by these formalizations. Their proofs remain in the manuscript.

\section{Scalar polynomials and uniqueness}\label{sec:scalar}
What can we learn about \(X\) by observing \(AX\) after \(k\) steps?
The return counts \(\phi_k\) from~\eqref{eq:return-counts}, also called
\emph{marks}~\cite[\S2, (2-6)]{ds}, add under disjoint union and
multiply under direct product. They determine every cycle coefficient.

Call \(k\) \emph{visible} when \(\phi_k(A)>0\), that is, when some
cycle length of \(A\) divides \(k\). Division by \(\phi_k(A)\) then
recovers the mark of \(X\). At every other index the product mark is
zero for every \(X\). Thus \(AZ=AZ'\) exactly when \(Z,Z'\) agree
in all visible marks. For the opening example \(A=C_2\), only the
even indices are visible. Both candidate quotients \(2C_1\) and
\(C_2\) have two returning states at every even step. Their numbers
of fixed points differ at the first step, which the product cannot detect.

\begin{samepage}
\begin{corollary}\label{cor:scalar}
Fix a nonconstant scalar polynomial $q(z)=\sum_{i=0}^r c_i z^i$
with nonnegative integral coefficients and $c_r>0$. Interpret a
coefficient $c_i$ as $c_i C_1$ and write $\mathcal{Q}$ for this polynomial on
systems. For explicit permutations $A,B$, deciding $A\mathcal{Q}(X)=B$ is
NP-complete and counting its quotient classes is $\#\mathrm P$-complete
under parsimonious reductions. Hardness holds under the cycle
restrictions of Theorem~\ref{thm:division}, with $A$ part of the input.
\end{corollary}
\end{samepage}
\begin{proof}
We will replace the target of each hard division instance by a target
\(B_{\mathcal{Q}}\) with exactly the same solutions \(X\). The reason this can
work is that marks add under disjoint union and multiply under direct
product. Hence \(\phi_k(\mathcal{Q}(X))=q(\phi_k(X))\), so we can apply \(q\)
to each visible mark separately.

For the constructed instance let $Y_0=Y(0)$ and $Y_*=Y(\bar x)$
at the feasible half assignment. Then $Y_0$ is signed integral,
$Y_*$ is nonnegative rational, and $AY_0=AY_*=B$.
In the constant yes branch use $Y_0=Y_*=C_1$.
In the constant no branch of Section~\ref{sec:bits} one may take
$Y_0=-3C_1+2C_2+C_3$ and $Y_*=(C_2+C_6)/2$,
which have the same stated properties by \eqref{eq:marks}.
Form $B_{\mathcal{Q}}=A\mathcal{Q}(Y_0)$. On visible indices its marks are
$\phi_k(A)q(\phi_k(Y_*))$, and on other indices they vanish.
Hence $B_{\mathcal{Q}}=A\mathcal{Q}(Y_*)$. Its cycle multiplicities are integral by
the first construction and nonnegative by the second. Its size
is $|A|q(|B|/|A|)>0$. Its cycle lengths are squarefree, since direct
products take least common multiples. For every permutation $X$,
strict increase of $q$ on the nonnegative reals gives
\[
 A\mathcal{Q}(X)=B_{\mathcal{Q}}
 \ \Longleftrightarrow\
 \phi_k(X)=\phi_k(Y_*)\ \text{for every visible }k
 \ \Longleftrightarrow\ AX=B .
\]
To compute \(B_{\mathcal{Q}}\) we enumerate the ordered tuples of terms of
\(Y_0\) in each signed product. There are polynomially many such
tuples for fixed \(r\), and each coefficient and cycle length has polynomial
bit length. The displayed size of \(B_{\mathcal{Q}}\) is polynomial, so we can
write out its successor table.

For membership, the positive summand \(c_r A X^r\) in a permutation
target forces \(X\) to be a permutation: a positive Cartesian power
of a nonsurjective map is still nonsurjective. Since \(q(n)\ge n\)
for integers \(n\ge1\), every solution has \(1\le |X|\le |B|\).
Guess one fixed-width multiplicity for each cycle length from \(1\)
to \(|B|\), rejecting empty histograms and total state counts above \(|B|\).
Evaluate \(A\mathcal{Q}(X)\) with the cycle product rule and compare
its cycle type with \(B\). All intermediate systems have at most
\(|A|q(|B|)\) states, a polynomial bound in the explicit input size
because \(q\) is fixed. Verification therefore takes polynomial bit
time. Each quotient class has exactly one accepting histogram.
\end{proof}

Suppose now that we know there is at most one quotient. How hard is
it to decide whether it exists? Another question starts with an
arbitrary instance and asks whether it has at most one quotient.
The bijection with satisfying assignments answers both.

\begin{corollary}\label{cor:unique}
If a deterministic polynomial-time algorithm distinguishes zero
quotient classes from exactly one on promised explicit permutation
instances, then $\mathrm{NP}=\mathrm{RP}$. Deciding whether there
is at most one quotient class is coNP-complete. Both statements
hold under the divisor and target restrictions of Theorem~\ref{thm:division}.
\end{corollary}
\begin{proof}
Apply Valiant--Vazirani isolation to a SAT instance~\cite{vv}.
An unsatisfiable formula always stays unsatisfiable. A satisfiable
one acquires exactly one solution with inverse-polynomial probability.
Use bounded-fan-in gates when converting to clauses of width at most
three, and force each gate output to equal its Boolean function.
Each accepted input then has
exactly one extension to the gate variables.
The parsimonious reduction preserves the promise in the two cases
just described. Run the promise algorithm for its polynomial time
bound, treating a missing answer as rejection, and accept if any
repetition reports one quotient. Its answers outside the promise
may be arbitrary.
Polynomially many independent repetitions give success probability
at least \(1/2\) on a satisfiable input. An unsatisfiable input always
gives zero quotients, so it can never be accepted.

For the second claim adjoin a fresh variable through a tautological clause.
The number of quotient classes is twice the number of satisfying
assignments. It is at most one exactly on unsatisfiable formulas.
Two distinct verified cycle histograms certify the complement.
\end{proof}

The promise here concerns a single pair $A,B$. Global injectivity
of the polynomial across all right-hand sides is a separate
tractable condition~\cite{pr}.

\paragraph{How many divisor cycles suffice?}
Our reduction uses a growing number of divisor cycles. What happens
with just two? For \(A=C_a+C_b\) with \(a=p^\alpha\) and \(b=q^\beta\)
powers of distinct primes, \(\lcm(a,b)\) has \((\alpha+1)(\beta+1)\)
positive divisors. The counting bound of Bridoux et al.\ therefore
applies with exponent four for two primes and nine for their squares,
even as \(p,q\) vary~\cite[Thm.~1]{bcpr}. Now allow arbitrary lengths
\(a,b\) with neither dividing the other. Can one polynomial-time
algorithm decide whether \(C_a+C_b\) divides an explicit permutation
\(B\), even when \(\lcm(a,b)\) may have arbitrarily many divisors?
Our reduction leaves this question open.

\section{Prime-square divisors in binary cycle lists}\label{sec:prime-squares}

A binary cycle list records the distinct lengths and their
multiplicities in binary. The same list can describe a permutation
with many more states than input bits. We now show that an arithmetic
restriction on the divisor already suffices for hardness in this
representation. The divisor has only prime-square lengths, each
occurring once, and their prime bases are distinct.

\subsection{Applying the interval construction}

Fix distinct odd primes \(p_1,\ldots,p_D\), where \(D\ge1\), and put
\(\Lambda=\prod_jp_j^2\). Use \(p_j\) and \(p_j^2\) as the two labels of a
full site in coordinate \(j\). In a face, use \(1\) for an unspecified
coordinate. Thus the lengths \(d_e=\prod_j e_j\) of all faces are
exactly the divisors of \(\Lambda\). The extension relation \(v\succeq e\),
the sums \(f_e\) from~\eqref{eq:faces}, and the interval rules from
Section~\ref{sec:intervals} stay the same. In particular all weights
\(d_v/d_e\) are integers. The capacities are zero or one in the
reduction below.

\begin{lemma}\label{lem:square-intervals}
Suppose some site has positive capacity and the intervals have a feasible
rational array. Set
\[
  A=C_4+\sum_{j=1}^D C_{p_j^2},\qquad
  Y(x)=\sum_e\bigl(z_e(x)C_{4d_e}+4(U_e-z_e(x))C_{d_e}\bigr),
  \qquad B=AY(0),
\]
with \(U_e=R_e-L_e\) and \(z_e(x)\) as in
Lemma~\ref{lem:realization}. Then \(B\) is a nonempty permutation, and
\(x\mapsto Y(x)\) is a bijection from feasible integral arrays to
quotient classes for \(AX=B\).
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:realization} with
\(Q_j=p_j^2\), \(H_j=\{p_j,p_j^2\}\), and \(\omega=4\).
The distinct odd prime bases give all required coprimality conditions,
and both labels are divisors greater than one of their \(Q_j\).
The displayed \(A,Y(x),B\) are exactly that construction.
\end{proof}

The choice \(\omega=4\) makes the guard a prime square too.
The support argument in Lemma~\ref{lem:realization} excludes the
intermediate factor \(h=2\): it would produce a target period whose
greatest common divisor with \(4\) is \(2\).

\subsection{Using two labels on every coordinate}

The labels \(p_j,p_j^2\) are the two divisors of \(p_j^2\) greater
than one. Let address digits \(0,1\) stand for these labels, respectively,
and use the construction of Section~\ref{sec:bits} with \(u=2\).
The copying geometry works for two digits: fixing either member of
a pair still leaves at most two points of its path. For \(n\ge1\), give the \(2n\) signed literals and padding distinct words
of length \(g=\lceil\log_2(2n+1)\rceil\), and duplicate each bit.
The pair path is now \(P=(00,01,11)\). There are three address slots
of \(2g\) bits and two plane bits: \(00,01,10\) name planes
\(1,2,3\), while \(11\) is inactive. On plane \(j\), activate
exactly the sites whose slot \(j\) is a duplicated literal address
and whose other two slots lie in \(P^g\). Active sites have capacity
one; all others have capacity zero. Choose a copying tree in each
literal's copy of \(P^g\times P^g\). The dimension is \(D=6g+2\).

A copying face fixes the plane and frees one bit in a varying slot, so it
contains exactly its two edge endpoints. A sign face fixes \(x\)
in slot \(j\), \(\neg x\) in slot \(k\ne j\), and padding in the
third, while freeing both plane bits. It sees just planes \(j,k\).
A clause face fixes its three literal addresses and frees the plane
bits, exposing three sites even when literals repeat. With positive
site weights, use \([\min(w_1,w_2),\max(w_1,w_2)]\) on two-site
faces and \([\min_i w_i,\sum_i w_i]\) on clause faces; give every
unmarked face its full interval. Copying faces fix the plane, sign
faces have one padding slot, and clause faces have none, so the
three kinds cannot conflict. A sign face determines its variable
and ordered plane pair; repeated clauses prescribe the same interval.

The two-site intervals force complementary bits. Along a copying tree
each edge reverses the parity of the number of \(01\) address pairs, while
all duplicated addresses have even parity. The copying principle
extends each literal bit uniquely to its copy. The six sign tests give the same
six-cycle as before, and the clause interval excludes exactly the
all-zero triple. Satisfying assignments therefore correspond
bijectively to feasible integral arrays, with inverse obtained by
reading one positive bit per variable. The all-half array is feasible:
\((w_1+w_2)/2\) lies between the two weights, and
\(\frac12\sum_i w_i\ge\min_i w_i\) on a clause face.

\begin{corollary}[Binary division by prime-square cycles]\label{cor:square-binary}
For binary cycle-list inputs restricted to divisors
\(A=C_4+\sum_{j=1}^D C_{p_j^2}\), with distinct odd primes \(p_j\)
and \(D\ge1\), deciding permutation division is NP-complete.
On this same family, counting quotient classes is
\(\#\mathrm{P}\)-complete under parsimonious polynomial-time reductions.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:square-intervals} to the Boolean faces just
constructed. Handle unused variables as in Section~\ref{sec:bits}.
For the empty conjunction with no variables take \(A=B=C_4+C_9\),
which has the one-state quotient. For an empty clause use the
one-axis construction with \(p_1=3\), both capacities one, and
interval \([4,8]\) on the unspecified face. Its possible integral
sums are \(0,3,9,12\); the half array has sum \(6\).
This gives \(B=16C_4+32C_9+4C_{12}+12C_{36}\) and no quotient.
The reduction preserves the number of assignments in every case.

Let \(T\) be the complete bit length of the source formula, with
the variable convention of Section~\ref{sec:bits}. The number of
sites and faces is at most \(3^D=T^{O(1)}\), since \(D=O(\log(T+2))\).
A deterministic sieve supplies the first \(D\) odd primes, with
\(p_*=O(D\log(2D+2))\) for the largest. All periods divide \(4\Lambda\).
Each \(W_e\le 2^D \Lambda\), so the signed contributions and their sums
have \(O(D\log(D+2))\) bits. A scan of the sites for each face
computes its weights and bounds. Enumerating all contributions
via \eqref{eq:marks} and combining equal lengths by sorting thus
takes polynomial bit time.

For membership, recognize the restricted divisor by exact integer
square roots and deterministic primality testing~\cite{aks}.
Check that length \(4\) and each odd-square length occurs once
and that at least one odd-square length occurs. Invalid inputs
are rejected and have count zero.
The cycle \(C_4\) gives a short list of every possible quotient
length. If \(t\) occurs in a quotient, then
\(r=\lcm(4,t)\) occurs in \(B\), and
\(t=r\gcd(4,t)/4\). For each target length \(r\), it therefore
suffices to try \(r,r/2,r/4\), keeping the positive integers with
\(\lcm(4,t)=r\).
Each retained candidate \(t\) determines its target length
\(r=\lcm(4,t)\) and the choice \(k=r/t\in\{1,2,4\}\). Since the
target lengths are distinct, no candidate occurs twice.
There are at most three candidates per target length.
A certificate gives one multiplicity of fixed bit width for every
candidate, including zeros. Width
\(\lceil\log_2(|B|+1)\rceil\) suffices and is polynomial in the
length of the binary input. Compute the cycle product by
\eqref{eq:marks} and check equality of the resulting list with \(B\).
The certificate is unique for each quotient class, so this proves
\(\#\mathrm{P}\) membership as well as NP membership.
\end{proof}

\subsection{Consequences in the explicit representation}

The reduction of Corollary~\ref{cor:square-binary} can also write out
the successor tables. The signed state count from
Lemma~\ref{lem:realization} gives
\[
 |B|=4|A|\sum_e d_e U_e
       \le 4|A|2^D\sum_v d_v\kappa_v
       \le 4|A|4^D \Lambda .
\]
The middle inequality counts each full site once for each choice of
specified coordinates. Since \(\log \Lambda=O(D\log(D+2))\), the two
tables have total size
\[
 N=|A|+|B|\le\exp\bigl(O(\log(T+2)\log\log(T+3))\bigr).
\]
Writing the \(O(N\log(2+N))\) successor-table bits takes time within
the same upper bound.

Write \(\mathrm{QP}\) for deterministic decision time
\(\exp(O((\log(\ell+2))^c))\) for some constant \(c\), on inputs
of bit length \(\ell\). Write \(\mathrm{FQP}\) for the corresponding
function class with binary outputs.

\begin{corollary}\label{cor:square-explicit}
For the same prime-square divisors given by explicit tables,
division is in \(\mathrm{QP}\) if and only if
\(\mathrm{NP}\subseteq\mathrm{QP}\).
Counting quotient classes is in \(\mathrm{FQP}\) if and only if
\(\#\mathrm{P}\subseteq\mathrm{FQP}\).
\end{corollary}

\begin{proof}
Let \(\ell\) be the expanded input's bit length. Since
\(\log(\ell+2)=O(\log(T+2)\log\log(T+3))\), an explicit-table
algorithm of time \(\exp(O((\log(\ell+2))^c))\), with \(c\ge1\),
would take time at most
\[
       \exp\bigl(O((\log(T+2))^{2c})\bigr)
\]
on the original formula, including the time to write the tables.
For decision this places 3-SAT in \(\mathrm{QP}\).
For counting, parsimony gives the exact 3-SAT count in
\(\mathrm{FQP}\). Completeness of these two source problems gives
the respective class inclusions. This is the same composition
principle as in~\cite[Thm.~1.1(ii)]{two-cycles}.
In the other directions use NP membership for explicit division
and \(\#\mathrm{P}\) membership for explicit permutation counting
from Corollary~\ref{cor:count}. Cycle decomposition recognizes the
restricted divisor in polynomial time.
\end{proof}

Bridoux et al.\ give a polynomial decision algorithm in the
explicit model for prime divisor lengths and ask about primitive
sets of prime powers~\cite[\S\S5--6]{bcpr}. The divisors above
are a special case of their prime-power family. A uniform
quasipolynomial algorithm for that family would put NP in
\(\mathrm{QP}\). The expansion bound gives this implication in
the explicit model, while Corollary~\ref{cor:square-binary} gives
NP-completeness in the binary model.

\appendix
\section{A local test for a nonnegative target}\label{app:nonnegative}

For this appendix, specialize the interval construction to pairwise
disjoint sets \(H_j\) of at least two primes, set
\(Q_j=\prod_{p\in H_j}p\), and take \(\omega\) to be a prime
outside these groups. The dimension may be \(D=1\).
For each face \(e\) with free coordinate \(j\), set \(e[p]=e[j:=p]\)
and put
\[
 S_L=\sum_{p\in H_j}pL_{e[p]},\qquad S_R=\sum_{p\in H_j}pR_{e[p]}.
\]
Then \(B=AY(0)\) has nonnegative coefficients exactly when
\([L_e,R_e]\cap[S_L,S_R]\ne\varnothing\) for every such pair \((e,j)\).

To see this, group the terms whose coordinates outside \(j\) agree
with \(e\), and vary coordinate \(j\) over \(1\) and \(H_j\).
After multiplication by \(C_{Q_j}\), these terms contribute
at length \(\omega d_eQ_j\) the coefficient
\(z_e+\sum_p pz_{e[p]}\). Substituting \(x=0\) gives
\[
\begin{array}{c|cc}
 & \omega d_eQ_j & d_eQ_j\\ \hline
 s(e)\text{ odd}  & R_e-S_L & \omega(S_R-L_e)\\
 s(e)\text{ even} & S_R-L_e & \omega(R_e-S_L).
\end{array}
\]
The other coefficient is obtained by subtracting the first from
\(U_e+\sum_p pU_{e[p]}\) and multiplying by \(\omega\).
Each axis is identified by its full
prime group. On that axis, the other labels and the presence of
\(\omega\) identify the two lengths. The guard contribution
\eqref{eq:guard} has separate lengths and nonnegative coefficients.
Hence both displayed differences must be nonnegative for each
pair \((e,j)\), which is precisely the interval test.

The local test is weaker than rational feasibility. In
Figure~\ref{fig:faces}, set the intervals at \((3,1)\) and
\((1,7)\) to \([1,1]\), leaving all the others at their defaults.
The test passes and \(B\) has \(7\,896\) states. But the requirements
\(7x=1\) and \(3x=1\) are inconsistent, so the strengthened support
and recovery argument rules out every quotient.

The requirement of at least two primes per group matters for the
local test. For example, take \(H_1=\{3,5\}\), \(H_2=\{7\}\),
\(\omega=2\), and \(\kappa_{(3,7)}=1\) as the sole positive capacity.
Set the intervals at \((1,1)\) and \((1,7)\) to \([8,8]\) and
\([0,1]\), and use defaults elsewhere. At \((1,1)\) in the second
coordinate the test compares \([8,8]\) with \([0,7]\).
Nevertheless \(B\) has nonnegative coefficients. At length \(14\),
the coefficient \(-1\) from \(C_7Y(0)\) is offset by \(2\) from
\(C_2Y(0)\). Here the single-prime group fails to distinguish
these two contributions.

\end{document}